\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=151mm,textheight=230mm,centering,headheight=13pt,headsep=15pt]{geometry}
\usepackage{amssymb,mathtools,microtype,xcolor}
\definecolor{ink}{RGB}{20,54,83}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={An ascending chain of singly generated verbal subgroups in the free group of rank two},
 pdfauthor={Mohit Dutta},pdfsubject={Kourovka Notebook, Problem 5.42},
 pdfkeywords={group identity, verbal subgroup, free group, graded presentation},
 pdfcreator={LaTeX},pdfdisplaydoctitle=true}
\usepackage{enumitem}
\setlist[enumerate]{leftmargin=2.3em,label=\textup{(\roman*)},itemsep=2pt,topsep=4pt}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Mat}{\operatorname{Mat}_2(\Z)}
\newcommand{\B}{\mathcal B}
\newcommand{\angles}[1]{\langle #1\rangle}
\newcommand{\arxivpaper}{\href{https://arxiv.org/abs/math/0312491}{arXiv:math/0312491v1}}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\makeatletter
\let\plainauthors\@setauthors
\renewcommand{\@setauthors}{%
  \plainauthors
  \par\nobreak\vspace{4pt}%
  \hbox to\textwidth{\hfil\normalfont\small\itshape Independent Researcher, Kolkata, India\hfil}%
  \par\nobreak\vspace{3pt}%
  \hbox to\textwidth{\hfil\normalfont\small 31 December 2026\hfil}\par\nobreak}
\makeatother
\begin{document}
\title[Verbal subgroups of the free group of rank two]{An ascending chain of singly generated verbal\\ subgroups in the free group of rank two}
\author{Mohit Dutta}
\date{}
\thanks{Preprint.}
\begin{abstract}
Problem 5.42 of the Kourovka Notebook is answered affirmatively.
It is proved that there exist two-variable words \(u_i\) whose verbal subgroups form a strictly
ascending chain in the free group of rank two. A reflection and a transformation
of order three combine two identities into a single word without adding
variables. The proof of strictness uses a central extension obtained from the
graded presentation of Ivanov and Storozhev. A single homomorphism on its central
kernel sends the successive verbal subgroups onto cyclic groups of orders
\(3,3^2,3^3,\ldots\).
\end{abstract}
\maketitle
\section{Introduction}

For a group \(G\) and a word \(u(x,y)\), write
\[
       u(G)=\angles{u(g,h)\mid g,h\in G}.
\]
If \(F=F(a,b)\) is the absolutely free group on \(a,b\), then \(u(F)\)
is the smallest fully invariant subgroup of \(F\) containing \(u(a,b)\).
Indeed, every pair of elements of \(F\) is the image of \((a,b)\) under
an endomorphism. This is the sense in which a single element generates
the verbal subgroup.

In the fifth issue of the Kourovka Notebook (1976), A.~Yu.~Ol'shanskii
asked whether these subgroups admit an infinite strictly ascending chain
in rank two \cite[Problem 5.42]{KN}. Kleiman obtained such chains in
sufficiently large rank. In particular, \cite[Corollary 8.11]{K} gives
rank \(89\), and the discussion on p.~36 of that paper singles out the
remaining rank-two question. An epimorphism from a larger free group onto \(F\) preserves
inclusion but can destroy strictness. The construction uses two variables
throughout.

\begin{thm}\label{main}
There is a sequence of words \(u_1,u_2,\ldots\in F(a,b)'\) such that
\[
       \{1\}\,\subsetneq\, u_1(F)\,\subsetneq\, u_2(F)\,\subsetneq\, u_3(F)
       \,\subsetneq\,\cdots\;\leq F'.
\]
More precisely, there is a homomorphism
\(\Lambda\colon\bigcup_{i\geq1}u_i(F)\to\Q/\Z\)
such that \(\Lambda(u_i(F))=3^{-i}\Z/\Z\) for every \(i\geq1\).
\end{thm}

The inclusions follow from substitutions valid in every group. Strictness
is proved in a quotient in which the image of a word value can be
prescribed as a function of
the two exponent-sum vectors of its arguments. In that quotient the index
\(i\) measures how many times one can multiply a value by \(6\) before
its dependence on a particular substitution disappears.

\section{Encoding two identities in one word}\label{encoding}

Write \(z=(x,y)\). Consider three transformations of ordered pairs in an
arbitrary group,
\begin{equation}\label{transform}
 s z=(x^3y^2,x^2y^3),\qquad
 t z=(y,(xy)^{-1}),\qquad j z=(y^{-1},x^{-1}).
\end{equation}
In compositions, the rightmost transformation acts first. Direct
substitution gives
\begin{equation}\label{symmetry}
 t^3=j^2=1,\qquad jtj=t^{-1},\qquad js=sj.
\end{equation}
For instance, \(t^2z=((xy)^{-1},x)\). The inversion in \(j\) ensures
that the reflection identity holds even for noncommuting inputs.

Let \(b_0(x,y)\) be any word for now. Set
\[
 f(z)=b_0(z)b_0(jz)^{-1},\qquad f_i(z)=f(s^i z)\quad(i\geq0).
\]
Thus \(f_0=f\) and \(f_i(jz)=f_i(z)^{-1}\). Define
\begin{align}
 R(z)&= f_1(z)^{-3} f(z) f_1(z)^{-3}, \label{Rdef}\\
 V_i(z)&=f_i(z)^{-1} f_i(tz)^2 f_i(z)^{-1},\label{Vdef}\\
 u_i(z)&=R(z)^{-1}V_i(z)\quad(i\geq1). \label{udef}
\end{align}

\begin{lem}\label{two}
In any group the identity \(u_i=1\) is equivalent to the two identities
\begin{equation}\label{pairlaws}
       f(z)=f(sz)^6,\qquad f_i(tz)^2=f_i(z)^2 .
\end{equation}
Consequently \(u_i(F)\leq u_{i+1}(F)\) for each \(i\geq1\).
\end{lem}
\begin{proof}
Suppose \(R(z)=V_i(z)\) for every \(z\). Since \(R(jz)=R(z)^{-1}\),
it follows that \(V_i(jz)=V_i(z)^{-1}\). By \eqref{symmetry} this is
\[
 f_i(z) f_i(t^{-1}z)^{-2} f_i(z)
       = f_i(z) f_i(tz)^{-2} f_i(z).
\]
Cancel and replace \(z\) by \(tz\). The result is
\(f_i(z)^2=f_i(t^2z)^2\). As \(t^2\) generates the same cyclic group
as \(t\), this proves the second identity. Hence \(V_i(z)=1\), so
\(R(z)=1\), giving the first identity. Conversely the two identities
make both factors of \eqref{udef} trivial.

The first identity gives \(f_i(z)=f_{i+1}(z)^6\) for all \(z\).
Consequently equality of the two squares at index \(i+1\) implies
equality at index \(i\), by raising the squares to the sixth power.
The quotient \(F/u_{i+1}(F)\) satisfies \(u_{i+1}=1\), so it satisfies
\(u_i=1\). This proves the inclusion.
\end{proof}

\section{A function on integer matrices}\label{matrices}

For \(z=(X,Y)\in F^2\) let \(M(z)=(\bar X\ \bar Y)\), with columns
in the abelianization \(F/F'=\Z^2\) in the ordered basis \((\bar a,\bar b)\).
The matrices of \(sz,tz,jz\) are \(M(z)S,M(z)T,M(z)J\), respectively, where
\begin{equation}\label{matdef}
 S=\begin{pmatrix}3&2\\2&3\end{pmatrix},\qquad
 T=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},\qquad
 J=\begin{pmatrix}0&-1\\-1&0\end{pmatrix}.
\end{equation}
In particular \(M(s^i(tz))=M(z)TS^i\). The order of these factors is
essential.

In the additive group \(\Q/\Z\), let \(c_0=0\). For \(m\geq1\) let
\(c_m\) be the unique element of \(3^{-m}\Z/\Z\) satisfying
\[
                  2^m c_m=3^{-m}+\Z.
\]
Multiplication by \(2\) is invertible on this group. Thus \(c_m\) has
order \(3^m\), and \(6c_{m+1}=c_m\) for \(m\geq0\).

\begin{lem}\label{colour}
There is a function \(g\colon\Mat\to\Q/\Z\), zero on singular matrices,
with the following properties for every \(M\in\Mat\) and \(i\geq1\).
\begin{align}
 g(MT)&=g(M), & g(MJ)&=-g(M), & 6g(MS)&=g(M),\label{gprops}\\
 g(S^i)&=c_i, & g(TS^i)&=0. \label{gexc}
\end{align}
\end{lem}
\begin{proof}
Consider the set of integral matrices
\[
 \B=\left\{ST^{a_1}ST^{a_2}\cdots ST^{a_m}J^e
       \ \middle|\ m\geq1,\ a_k\in\{0,1,2\},\ e\in\{0,1\}\right\}.
\]
On \(\B\) put \(g(M)=\sgn(\det M)c_m\), and put \(g(M)=0\)
elsewhere. This is unambiguous because \(|\det M|=5^m\).
The identities \(JTJ=T^{-1}\) and \(T^3=J^2=I\) show that right
multiplication by \(T\) and by \(J\) permutes \(\B\). Their determinants
are \(1\) and \(-1\), giving the first two equalities of \eqref{gprops}.

Reduce the matrices modulo \(5\). In \(\F_5^2\) the kernel and image
of \(S\) are the lines
\[
 K=\angles{(1,1)^{\mathsf t}},\qquad L=\angles{(1,-1)^{\mathsf t}} .
\]
The three lines \(L,TL,T^2L\) have slopes \(-1,2,3\), respectively.
None equals \(K\). Therefore every product in \(\B\) has rank one
modulo \(5\), image \(L\), and kernel \(J^{-e}T^{-a_m}K\).
Indeed, reading from right to left, every new factor \(ST^a\)
takes the previous image line \(L\) isomorphically onto \(L\).

If \(MS\in\B\), its kernel modulo \(5\) contains \(K\), and so equals
\(K\). Since \(J\) preserves \(K\) and the three lines \(K,TK,T^2K\)
are distinct, \(a_m=0\). Commuting the last \(S\) past \(J^e\) and
cancelling over \(\Q\) shows that \(M\) belongs to \(\B\) with one fewer
factor \(S\), or \(M=J^e\) if \(m=1\). Conversely, every \(M\in\B\)
satisfies \(MS\in\B\). This proves \(6g(MS)=g(M)\) in every case,
including \(M=J^e\) since \(6c_1=0\).
Finally \(S^i\) belongs to \(\B\), while \(TS^i\) has image \(TL\ne L\)
modulo \(5\). This proves \eqref{gexc}.
\end{proof}

\section{Separation of the verbal subgroups}\label{sep}

The next proposition converts a function of two exponent-sum vectors
into a homomorphism defined on a subgroup of \(F\).
Its proof occupies Sections~\ref{graded} and~\ref{nonvanish}.

\begin{prop}\label{realize}
There are a two-variable word \(b_0\) and a normal subgroup
\(N\leq F'\) containing \(b_0(F)\) with the following property.
For every abelian group \(D\), written additively, and every function
\(g\colon\Mat\to D\) vanishing on singular matrices, there is a
homomorphism
\[
           \lambda\colon N/[F,N]\longrightarrow D
\]
such that for all \(z=(X,Y)\in F^2\),
\begin{equation}\label{prescribe}
           \lambda\big(b_0(z)[F,N]\big)=g(M(z)).
\end{equation}
\end{prop}

\begin{proof}[Proof of Theorem~\ref{main}]
Let \(g\) be the function constructed in Lemma~\ref{colour}.
Choose \(b_0,N,\lambda\) as in Proposition~\ref{realize} and set
\(\Lambda(X)=\lambda(X[F,N])\) for \(X\in N\). The words in
\eqref{Rdef}--\eqref{udef} take values in \(N\). For \(M=M(z)\), substitution gives
\[
 \Lambda(f_i(z))=2g(MS^i),\qquad
 \Lambda(R(z))=2g(M)-12g(MS)=0.
\]
Consequently
\begin{equation}\label{witness}
 \Lambda(u_i(z))=4\big(g(MTS^i)-g(MS^i)\big).
\end{equation}
Multiplication by \(6^i\) sends the right side to
\(4(g(MT)-g(M))=0\). All values of \(g\) have order a power of
\(3\), so the image of \(u_i(F)\) lies in \(3^{-i}\Z/\Z\).
At \(z=(a,b)\), equation~\eqref{gexc} gives
\[
                      \Lambda(u_i(a,b))=-4c_i,
\]
an element of order exactly \(3^i\). This gives the claimed images upon
restricting \(\Lambda\) to the subgroup in the theorem. In particular
\(u_{i+1}(a,b)\notin u_i(F)\). Lemma~\ref{two} now proves the strict
inclusions, and \(u_i(F)\leq N\leq F'\) proves the remaining assertion.
\end{proof}

\begin{cor}\label{ranks}
The same words give strictly ascending chains in every free group of
rank at least two. The varieties defined by the respective single
identities \(u_i=1\) form a strictly descending chain.
\end{cor}
\begin{proof}
The inclusion argument in Lemma~\ref{two} applies in every group.
An epimorphism onto \(F\) preserves verbal subgroups under direct image,
so strictness in \(F\) suffices for the assertion about free groups.
The group \(F/u_i(F)\) satisfies \(u_i=1\) and fails \(u_{i+1}=1\) on
the images of the free generators.
\end{proof}

\section{Prescribing values in a central extension}\label{graded}

\subsection{The word and the presentation}
Use the parameters \(h,d,n\) of Ivanov and Storozhev~\cite{IS},
with \(20\mid h\) and \(n\gg d\gg h\gg1\). The numbering follows
the preprint version of that paper. The commutator convention is
\([x,y]=xyx^{-1}y^{-1}\). Put \(k=h/2\), let
\(\epsilon_1,\ldots,\epsilon_h\) repeat the block
\((1,1,1,-1,1,1,-1,-1,-1,-1)\), and define
\[
 \begin{aligned}
 v(x,y)&=[((x^d y^d)^d x^d)^d,x^d]^d y,\\
 m_\ell&=n+2(\ell-1) &&(1\leq\ell<k),\\
 m_k&=n+2(k-1)+k,\\
 m_{k+\ell}&=-(n+2\ell-1) &&(1\leq\ell\leq k).
 \end{aligned}
\]
For two formal inputs define
\begin{equation}\label{outer}
 P(U,V)=\prod_{\ell=1}^{h}U^{\epsilon_\ell}V^{m_\ell},
 \qquad b_0(x,y)=P(x,v(x,y)),
\end{equation}
with product in increasing order. Here \(v\) and \(b_0\) are exactly
\(v_1\) and \(w_1\) in \cite[(1)--(2)]{IS}. In particular
\[
       \sum_\ell\epsilon_\ell=0,\qquad
       \sum_{\ell=1}^k m_\ell=kn+k^2=-\sum_{\ell=k+1}^h m_\ell .
\]
Thus for central elements \(c,c'\) in any group,
\begin{equation}\label{balanced}
                    P(Uc,Vc')=P(U,V).
\end{equation}
The vanishing of the two exponent sums in the \emph{outer} word is
important here.

Let \(v_2=[v^d,x^d]\) and \(w_2=yv_2^{n^2+1}
\prod_{\ell=2}^h v^{\epsilon_\ell}v_2^{n^2+\ell}\), as in
\cite[(1), (3)]{IS}. Set
\[
 N=b_0(F)w_2(F),\qquad G=F/N,\qquad H=F/[F,N],\qquad C=N/[F,N].
\]
Both defining words belong to \(F'\), so \(N\leq F'\) and both
\(G\) and \(H\) have the same abelianization \(\Z^2\) as \(F\).
The kernel \(C\) of \(H\to G\) is central. The argument requires three features of
the graded presentation, since independence of the defining relators
alone does not imply \eqref{prescribe}.

\begin{enumerate}
\item
Write \(G(r)\) for the group defined by relators of ranks at most \(r\)
in \cite[\S2]{IS}, with \(G(0)=F\). Their direct limit is \(G\)
by \cite[Lemma 13]{IS}. The presentation satisfies Ol'shanskii's
condition~R by \cite[Lemma 1]{IS}. Hence the images in \(H\) of the
defining relators, with their specified orientations, form a free abelian
basis of \(C\), by \cite[Corollary 31.1]{O}. This assertion concerns the
selected defining relators of the presentation.

\item
Every nonidentity element of \(G\) is conjugate to a nonzero power
of a period \(A\) of some rank \(r=|A|\). Here and below \(|A|\)
is word length. This follows from maximality of the period sets in
\cite[\S2]{IS} and \cite[Theorem 26.4]{O}. A period at rank \(r\)
is simple in rank \(r-1\), in the sense of \cite[\S25]{O}.
All periods in this presentation are of the second kind, with no
torsion relators. Conjugacies or equalities in the limit hold at some
finite rank, since their deductions use finitely many relators.

\item
For noncommuting pairs in \(G(r-1)\), conjugacy of their \(v\)-values
implies simultaneous conjugacy of the ordered pairs
\cite[Lemma 12]{IS}. Fix a period \(A\) of rank \(r\) and an integer
\(q\ne0\). Suppose \(v(X,Y)\) is conjugate to \(A^q\) in \(G(r-1)\)
and \(b_0(X,Y)\ne1\) there. Section~2 of \cite{IS} selects one
representative \((X_0,Y_0)\) for its class, defined by simultaneous
conjugacy of \((v,b_0)\) in that group. For this class the relator
in \cite[(4)]{IS} is
\begin{equation}\label{selected}
       P(D_0,A^q),\qquad
       D_0=W_0^{-1}X_0W_0,\quad W_0^{-1}v(X_0,Y_0)W_0=A^q
       \quad\text{in }G(r-1).
\end{equation}
Here \(D_0\) denotes a shortest representative in rank \(r-1\).
The input \(Y_0\) includes the conjugation denoted by a bar in \cite{IS}.
The two families of relators are separated in the verification of
condition~R in \cite[Lemma 1]{IS}.
\end{enumerate}

For clarity, one can also check directly that a defining word in
\eqref{selected} cannot carry two different pairs of columns. Suppose
two expressions of this form coincide letter for letter, with data
\(A,q,D_0\) and \(A',q',D'_0\). The length of the first is
\(h(|D_0|+(n+k)|q||A|)\). Since \(|D_0|<d|A|\) and likewise for
the second expression by \cite[Lemma 9]{IS}, the numbers
\(|q||A|\) and \(|q'||A'|\) differ by a factor less than two.
The first long blocks therefore overlap in more than
\(|A|+|A'|\) letters, since \(n\gg d\). By periodicity their primitive
cyclic roots agree up to cyclic rotation in the directions of reading.
Indeed a segment of periods \(a,b\) and length at least \(a+b\)
has period \(\gcd(a,b)\), by successive subtraction of the smaller
period. Periods are cyclically reduced and are not proper powers, by
simplicity. Thus \(|A|=|A'|\), and the choice of periods up to conjugacy
and inversion gives \(A=A'\). The signs agree, since a nontrivial
free group element is never conjugate to its inverse. The length
formula and \(n>d\) then give \(q=q'\). By \cite[Lemma 12]{IS} the
two representative pairs are simultaneously conjugate in rank \(r-1\),
as required.

\subsection{Locating the word value}
The verification of the nontriviality hypothesis in (iii) relies on the
following lemma, proved in Section~\ref{nonvanish}.

\begin{lem}\label{blocks}
Let \(A\) be a period of rank \(r\), and let \(D_0\) be a shortest word
in its class in \(G(r-1)\) with \(|D_0|<d r\) and
\(D_0\notin\angles{A}\) there. Then
\(P(D_0,A^q)\ne 1\) in \(G(r-1)\) for every nonzero integer \(q\).
\end{lem}

\begin{lem}\label{locate}
For words \(X,Y\) whose images do not commute in \(G\), the value
\(b_0(X,Y)\) in \(H\) is one of the basis elements in \eqref{selected}.
Its two abelianization columns are \((\bar X,\bar Y)\).
\end{lem}
\begin{proof}
The word \(v(X,Y)\) is nontrivial in \(G\), by \cite[Lemma 7]{IS}
applied at finite ranks. Choose a rank \(r\) period \(A\) and
\(q\ne0\) such that \(v(X,Y)\) is conjugate to \(A^q\) in \(G\).
Choose \(l\geq r\) large enough for this conjugacy to hold in \(G(l)\).
The pair is still noncommuting there.

Use the normalization preceding \cite[Lemma 6]{IS} in \(G(l)\).
After simultaneous conjugation and replacement by representatives,
write the pair as \((X_1,Y_1)=(B^b,Z E^e Z^{-1})\) and choose \(W\)
so that \(W^{-1}v(X_1,Y_1)W=A^q\) in \(G(l)\). The period \(A\)
itself can be used in this normalization by \cite[Lemma 3]{IS}
and \cite[Lemma 25.17]{O}. With \(\zeta\) as in
\cite[\S2]{IS}, the relevant estimates are
\begin{equation}\label{lengths}
 |q|\leq10\zeta^{-1},\qquad |W|<\zeta^{-1}|q|r,\qquad
 |X_1^d|+|Y_1^d|<8\zeta^{-6}d^{-3}|q|r .
\end{equation}
Here \(Y_1^d\) is written \(ZE^{de}Z^{-1}\).
The first two estimates are (20), (22) in \cite{IS}. The third is
the combination of (13)--(15), (17) and (21) used in the proof of
\cite[Lemma 13]{IS}. These estimates require only noncommutation
of the pair.

The equality involving \(W\) already holds in \(G(r-1)\).
Indeed, writing \(L=|X_1^d|+|Y_1^d|\), the displayed formula for \(v\)
gives \(|v(X_1,Y_1)|<5d^3L\) for sufficiently large \(d\).
Thus a disc for \(W^{-1}v(X_1,Y_1)WA^{-q}\) has boundary length at most
\[
     (40\zeta^{-6}+2\zeta^{-1}+1)|q|r < nr/2 .
\]
The parameters in \cite{IS} are chosen with \(n\) sufficiently large
after \(\zeta\) and \(d\).
In a reduced disc, \cite[Lemmas 20.4, 23.16, 26.5]{O} exclude every cell
of rank at least \(r\) at this perimeter. This is the short-diagram
argument of \cite[Lemma 13]{IS}, here using the bound for \(W\) directly.

Choose \(D\) shortest in rank \(r-1\) representing \(W^{-1}X_1W\).
By \eqref{lengths},
\[
       |D|\leq 2|W|+|X_1|<3\zeta^{-1}|q|r<dr.
\]
If \(D\) belonged to \(\angles{A}\) in \(G(r-1)\), then \(X_1\)
would commute with \(v(X_1,Y_1)\) in \(G(l)\), contradicting the
nonvanishing of \(v_2(X_1,Y_1)\) in \cite[Lemma 8]{IS}.
Lemma~\ref{blocks} therefore applies. It shows that \(b_0(X_1,Y_1)\),
conjugate to \(P(D,A^q)\) in \(G(r-1)\), is nontrivial there. Thus
the class of \((X_1,Y_1)\) does occur at rank \(r\).

By (iii) its representative \((X_0,Y_0)\) is simultaneously conjugate
to \((X_1,Y_1)\) in \(G(r-1)\), hence to \((X,Y)\) in \(G\).
This preserves the abelianization columns. Lifting to \(H\) introduces
only central factors in the two inputs. They do not affect \(b_0\),
whose exponent sums vanish, and its value is central. Finally, lifting
the two equalities in \eqref{selected} also introduces only central
factors, this time in the inputs of \(P\). Equation~\eqref{balanced}
gives the exact equality
\[
           b_0(X,Y)=b_0(X_0,Y_0)=P(D_0,A^q)\quad\text{in }H .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{realize}]
Assign to the basis element in \eqref{selected} the value
\(g(M(X_0,Y_0))\), and to each member of the other family the value
zero. Since \(C\) is free abelian on these elements, this assignment
extends to a homomorphism. Lemma~\ref{locate} proves
\eqref{prescribe} for noncommuting images in \(G\).

If the images of \(X,Y\) commute in \(G\), then their abelianization
vectors are dependent. Indeed, commuting elements lie in a common
cyclic subgroup by \cite[Corollary 25.2]{O} at a finite rank where
they commute. Choose a lift of a generator of this cyclic subgroup. The images of \(X,Y\)
in \(H\) are powers of that lift times central factors, so they commute.
Consequently \(b_0(X,Y)=1\) by the vanishing exponent sums, and both
sides of \eqref{prescribe} vanish.
\end{proof}

\section{Nonvanishing before the defining rank}\label{nonvanish}

The proof of Lemma~\ref{blocks} uses the disc argument of
\cite[Lemma 39.12]{O}. For that lemma the long powers in a boundary word
have the same sign. In \eqref{outer} both signs occur, so one must also
exclude long contacts between oppositely oriented periodic arcs.
The details below follow the terminology of
\cite[\S\S20--26]{O}. In particular, a contiguity submap between two
boundary sections has two arcs on those sections and two connecting
sides. A rank here refers to a stage of a graded presentation.

\begin{proof}[Proof of Lemma~\ref{blocks}]
Suppose the word is trivial in \(G(r-1)\). Its cyclic expression consists
of \(h\) long blocks \(A^{q m_\ell}\) separated by words \(D_0^{\pm1}\).
The long blocks have length at least \(nr\). Every intervening word is
geodesic in rank \(r-1\), has length less than \(dr\), and represents
an element outside \(\angles{A}\). The diagram estimates apply with
\(\lfloor n/2\rfloor\) as the lower exponent parameter
in \cite[\S25]{O}. It is still sufficiently large and the lower bounds
in condition~R only become weaker. There are no first-kind periods.

Choose a consecutive portion of this cyclic expression
\[
                  s_0 t_1 s_1\cdots t_l s_l
\]
which spans at least three and at most \(h\) blocks, where the \(t_i\)
are the full intervening words and the \(s_i\) are the full long blocks
except that \(s_0,s_l\) may be a nonempty suffix and prefix, respectively.
Require that this portion can be closed by a word \(p\) of length less
than \(dr\) in \(G(r-1)\). This is possible by leaving out just one
intervening word. Minimize first \(l\) and then the length of the portion,
and take \(p\) geodesic.

Consider a reduced disc diagram of rank at most \(r-1\) with this
boundary. It is a B-map, and each \(s_i\) is smooth of rank \(r\)
by \cite[Lemma 26.5]{O}, since \(A\) is simple in rank \(r-1\).
It remains to verify that this is a disc C-map as in \cite[\S23.1]{O}, with first-kind
sections \(s_0,\ldots,s_l\), short sections \(t_1,\ldots,t_l,p\)
and a trivial second-kind section. The other end connector can be taken
empty. Conditions C1--C5 follow from the lengths and geodesicity above,
since \(l\geq2\). Condition C7 is vacuous because the disc has no cell
of rank \(r\).

For C6 take any contiguity submap between sections \(s_i,s_j\), with
\(i\leq j\). Its connecting sides have length less than
\(2h\varepsilon^{-1}r\) by \cite[Lemma 21.1]{O}. Here \(\varepsilon\)
is the small parameter of the graded presentation, and
\(2h\varepsilon^{-1}+2<d\). Take \(\zeta^{-1}\) irrational,
which is allowed by the successive parameter choices in \cite[\S2]{IS}. Suppose one of its two arcs has length at
least \(\zeta^{-1}r\).

\begin{enumerate}
\item If the two arcs read the same periodic direction, this contradicts
\cite[Lemma 25.8]{O} applied to the subdiagram. This also covers
\(i=j\).

\item If \(j=i+1\) and the directions are opposite, apply
\cite[Lemma 25.10]{O} to the periods \(A,A^{-1}\) of equal length.
The two periodic arcs are \(A\)-compatible. In other words, phase
vertices of the two powers are joined by a path labelled by a power
of \(A\) in the group of the diagram. Following the portions of the
blocks from those vertices to the intervening word changes this label
only by powers of \(A\) on the two sides. The disc therefore gives
\(t_j\in\angles{A}\) in rank \(r-1\), which is impossible. This is the
adjacent-section argument in \cite[Lemma 26.4, step 3]{O}.

\item If \(j\ge i+2\), use the connecting side facing the portion
between the two arcs. It closes a shorter portion starting in \(s_i\)
and ending in \(s_j\), still containing at least one complete interior
block. If necessary, extend either end by one letter along its arc so
that both end blocks are nonempty. This increases the closing length
by at most two, leaving it below \(dr\). If \(j-i<l\) the number of
intervening words has decreased. Otherwise a positive length has
been removed from the end blocks, because one arc had length at least
\(\zeta^{-1}r>2\). Either case contradicts the minimal choice.
\end{enumerate}

This proves C6. As in \cite[Lemma 26.4, steps 5--6]{O}, the cutting
argument only uses the two short connecting sides and the absence of
a long contact across a single intervening word. Now
\cite[Lemma 23.18(2)]{O} forces a contiguity submap from a complete
interior section to the second-kind section, which has length zero.
This contradiction proves the lemma.
\end{proof}

\begin{remark}
The central extension is used only for the separation in
\eqref{witness}. In particular, the inclusion proof does not assume
that any group satisfying \(u_i=1\) has central \(b_0\)-values.
\end{remark}

\end{document}